\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=25mm]{geometry}
\usepackage{microtype}
\usepackage{url}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PG}{\mathrm{PG}}
\newcommand{\AG}{\mathrm{AG}}
\newcommand{\Frob}{\operatorname{Frob}_8}
\newcommand{\ord}{\operatorname{ord}}

\title{Eight New Steiner Systems $S(2,9,v)$ via Frobenius-Twisted Relative Difference Families}

\author{Christopher Nelson\\
\small Multitude Observatory -- Multipass AI LLC\\
\small ORCID: \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}

\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct explicit Steiner systems $S(2,9,v)$ (equivalently $2$-$(v,9,1)$ balanced incomplete block designs) for eight previously undecided orders from the \emph{Handbook of Combinatorial Designs} (Abel and Greig, 2007, Section~II.3.1, Tables~3.11 and~3.12): $v \in \{2233, 2241, 2889, 3097, 3105, 4833, 7425, 10017\}$. Seven of these orders arise from five explicit $9$-GDDs of type $72^q$ for the primes $q \in \{31, 43, 67, 103, 139\}$ (of which $q = 31, 43, 67$ are also new entries for $t < 100$ in Handbook Table~3.21), built on $(\F_8 \times \Z_3^2) \times \Z_q$ by lifting a single $6$-block $\Frob$-invariant $(G_{72}, 9, 6)$-strong difference family under the Frobenius-twisted automorphism $\Phi(a, c_0, c_1, x) = (a^2, c_0, c_1, w_\Phi x)$ of odd order $(q-1)/2$, and filling groups with $\PG(2,8)$ ($+1$ point) or $\AG(2,9)$ ($+9$ points). The eighth order, $v = 2889$, arises from an explicit $9$-GDD of type $8^{361}$ on $\F_8 \times \F_{361}$ generated by eight seed blocks invariant under $T^5$, where $T(a,x) = (a^2, (3+y)x)$ has order~$15$ in $\F_8 \times \F_{19}[y]/(y^2-2)$. Each of the five designs with $v = 72q + 9$ contains an explicit parallel class of $8q+1$ pairwise disjoint blocks, hence also yields a $9$-GDD of type $9^{8q+1}$. Together with recent 2025--2026 constructions and literature updates, these eight designs reduce the number of undecided orders for $S(2,9,v)$ from $57$ to~$49$. All seed blocks are printed verbatim, and a self-contained standard-library Python verification program in the ancillary files reconstructs all eight designs and verifies every unordered pair exactly once.
\end{abstract}

\section{Introduction and Main Results}

\begin{definition}
A \emph{Steiner system} $S(2,k,v)$ (equivalently a $2$-$(v,k,1)$ \emph{balanced incomplete block design}, or $\mathrm{BIBD}(v,k,1)$) is a pair $(V,\mathcal{B})$ consisting of a $v$-element point set $V$ and a family $\mathcal{B}$ of $k$-element subsets of $V$ (called \emph{blocks}) such that every unordered pair $\{p,p'\} \subset V$ ($p \neq p'$) is contained in exactly one block of $\mathcal{B}$. Necessary divisibility conditions for existence are $v - 1 \equiv 0 \pmod{k-1}$ and $v(v-1) \equiv 0 \pmod{k(k-1)}$, in which case every point lies in $r = (v-1)/(k-1)$ blocks and $|\mathcal{B}| = v(v-1)/(k(k-1))$. For $k = 9$, these necessary conditions are equivalent to $v \equiv 1 \text{ or } 9 \pmod{72}$ ($v \ge 9$).
\end{definition}

\begin{definition}
A \emph{$k$-GDD of type $g^u$} (a uniform group divisible design with block size~$k$, index~$1$, and $u$ groups of size~$g$) is a triple $(X,\mathcal{G},\mathcal{A})$ where $|X| = gu$, $\mathcal{G} = \{G_0,\dots,G_{u-1}\}$ is a partition of $X$ into $u$ subsets (called \emph{groups}) of size~$g$, and $\mathcal{A}$ is a family of $k$-subsets of $X$ such that every pair of points from distinct groups lies in exactly one block of $\mathcal{A}$ and no pair of points from the same group lies in any block of $\mathcal{A}$. A \emph{parallel class} in a design $(V,\mathcal{B})$ is a subfamily of pairwise disjoint blocks whose union is~$V$.
\end{definition}

The main result of this paper is the explicit construction and verification of six relative-difference-family group divisible designs and eight previously undecided Steiner systems $S(2,9,v)$.

\begin{theorem}\label{thm:main}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item Explicit $9$-GDDs of type $72^q$ exist for each prime $q \in \{31, 43, 67, 103, 139\}$, and an explicit $9$-GDD of type $8^{361}$ exists. In particular, $t \in \{31, 43, 67\}$ are new entries for $t < 100$ absent from Abel and Greig~\cite[Section~II.3.1, Table~3.21]{AG07}.
\item Explicit Steiner systems $S(2,9,v)$ exist for the eight orders
\[
  v \in \{2233,\; 2241,\; 2889,\; 3097,\; 3105,\; 4833,\; 7425,\; 10017\},
\]
all of which were listed as undecided in~\cite[Section~II.3.1, Tables~3.11 and~3.12]{AG07}.
\item Each of the five designs $S(2,9,72q+9)$ for $q \in \{31, 43, 67, 103, 139\}$ (that is, $v \in \{2241,\allowbreak 3105,\allowbreak 4833,\allowbreak 7425,\allowbreak 10017\}$) contains an explicit parallel class of $v/9 = 8q+1$ pairwise disjoint blocks, and therefore also yields a $9$-GDD of type $9^{8q+1}$ (cf.~\cite[Remark~3.16(5)]{AG07}).
\end{enumerate}
\end{theorem}

Table~\ref{tab:summary} summarizes the parameters, intermediate group divisible designs, fillings, and block statistics for all eight designs of Theorem~\ref{thm:main}.

\begin{table}[htbp]
\centering
\caption{Parameters of the eight new Steiner systems $S(2,9,v)$ constructed in this paper.}
\label{tab:summary}
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rlllrrc@{}}
\toprule
$v$ & Handbook II.3.1 & Intermediate GDD & Filling & Blocks $b$ & Degree $r$ & Parallel class \\
\midrule
$2233$  & Table~3.11, $t=31$  & $9$-GDD$(72^{31})$  & $+1$, $\PG(2,8)$        & $69{,}223$      & $279$  & --- \\
$2241$  & Table~3.12, $t=31$  & $9$-GDD$(72^{31})$  & $+9$, $\AG(2,9)$        & $69{,}720$      & $280$  & $249$ blocks \\
$2889$  & Table~3.12, $t=40$  & $9$-GDD$(8^{361})$  & $+1$, $G_x\cup\{\infty\}$ & $115{,}881$   & $361$  & --- \\
$3097$  & Table~3.11, $t=43$  & $9$-GDD$(72^{43})$  & $+1$, $\PG(2,8)$        & $133{,}171$     & $387$  & --- \\
$3105$  & Table~3.12, $t=43$  & $9$-GDD$(72^{43})$  & $+9$, $\AG(2,9)$        & $133{,}860$     & $388$  & $345$ blocks \\
$4833$  & Table~3.12, $t=67$  & $9$-GDD$(72^{67})$  & $+9$, $\AG(2,9)$        & $324{,}348$     & $604$  & $537$ blocks \\
$7425$  & Table~3.12, $t=103$ & $9$-GDD$(72^{103})$ & $+9$, $\AG(2,9)$        & $765{,}600$     & $928$  & $825$ blocks \\
$10017$ & Table~3.12, $t=139$ & $9$-GDD$(72^{139})$ & $+9$, $\AG(2,9)$        & $1{,}393{,}476$ & $1252$ & $1113$ blocks \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Status of the $S(2,9,v)$ existence problem}

In the second edition of the \emph{Handbook of Combinatorial Designs}, Abel and Greig~\cite[Section~II.3.1, Tables~3.11 and~3.12, p.~74]{AG07} listed $91$ admissible orders $v$ for which the existence of an $S(2,9,v)$ remained undecided: $47$ values of $t$ for $v = 72t+1$ (Table~3.11) and $44$ values of $t$ for $v = 72t+9$ (Table~3.12). Subsequent publications and recent December~2026 updates accounted for $34$ of these $91$ orders:
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item Costa, Feng, and Wang~\cite{CFW18} constructed $S(2,9,2025)$ ($1$ order) via a strong difference family;
\item Wang, Feng, and Wang~\cite{WFW21} constructed five further orders ($2665, 3817, 4393, 7353, 12537$) via strong difference families;
\item Hetman constructed $S(2,9,289)$~\cite{Het26} ($1$ order) and $S(2,9,369)$, $S(2,9,3321)$~\cite{Het25} ($2$ orders);
\item Kova\v{l} and Hetman~\cite{KH26a} constructed $18$ orders (873, 2881, 2961, 4257, 4825, 4897, 4905, 5401, 5473, 5481, 6049, 6129, 6769, 6777, 10665, 13185, 14113, 16497) on 13~December~2026, and in version~1.1~\cite{KH26b} on 24~December~2026 added explicit designs for $4321$ and $6913$ ($2$ orders);
\item Veeraganti~\cite{Vee26} on 24~December~2026 constructed a cyclic $S(2,9,3241)$ ($1$ order), gave the same constructions for $4321$ and $6913$, and traced $4$ further orders ($13753, 13833, 13969, 15057$) to the $S(2,9,1449)$ of Buratti and Zuanni~\cite{BZ98} combined with the recursions of Du~\cite{Du94} (also cited in~\cite{KH26b}).
\end{itemize}
This left $91 - 34 = 57$ undecided orders (tabulated in Table~3 of~\cite{Vee26}). All eight orders of Theorem~\ref{thm:main} belong to this $57$-element set, reducing the remaining undecided list to $49$ orders:
\begin{align*}
  v = 72t+1\text{ (28 orders):}\quad & 145, 217, 361, 505, 793, 865, 1081, 1441, 1513, 1585,\\
  & 1729, 1945, 2305, 2449, 2737, 3025, 3385, 3601, 3745,\\
  & 4033, 4465, 6625, 7345, 9505, 12529, 14473, 14689, 15049;\\
  v = 72t+9\text{ (21 orders):}\quad & 153, 225, 297, 945, 1017, 1305, 1593, 1665, 1809, 1881,\\
  & 1953, 2385, 2457, 2745, 3393, 3753, 4401, 4473, 6705,\\
  & 14553, 14625.
\end{align*}
One order in this list, $4401 = 72 \cdot 61 + 9$, may in fact already be decided. By Lemma~\ref{lem:fill9}, an $S(2,9,4401)$ exists as soon as a $9$-GDD of type $72^{61}$ does. The $S(2,9,4393)$ of~\cite{WFW21} ($4393 = 72 \cdot 61 + 1$) was obtained from strong difference families; if, as the factorization $4392 = 72 \cdot 61$ suggests, it comes from a difference family relative to a subgroup of order~$72$, then that family gives a $9$-GDD of type $72^{61}$ as in Lemma~\ref{lem:rdf}. We could not consult the full text of~\cite{WFW21} to confirm this, so $4401$ is kept in the list, as it is in Table~3 of~\cite{Vee26}.

Note that applying the $+1$ filling (Lemma~\ref{lem:fill1}) to our $9$-GDDs of type $72^q$ at $q = 67, 103, 139$ also produces $S(2,9,4825)$, $S(2,9,7417)$, and $S(2,9,10009)$; however, $4825$ was already settled in~\cite{KH26a} and $7417, 10009$ were already known prior to~\cite{AG07}, so those three orders are not claimed as new. Finally, no further listed orders in Tables~3.11--3.12 follow directly from the eight new orders via the truncated transversal design recursion~\cite[Example~3.24]{AG07}, because that recursion requires ingredients of size roughly at most $v/9$ whereas $9 \cdot 2233 = 20{,}097$ exceeds the largest listed order ($16{,}497$).

\section{Standard Construction Lemmas}

Our constructions rely on four elementary and well-known lemmas from design theory (cf.~\cite{AG07,Bur95,Bur99,CFW18}), whose short proofs are included so that this note is completely self-contained.

\begin{lemma}[Relative difference family to GDD]\label{lem:rdf}
Let $(H,+)$ be a finite abelian group of order $gu$ with a subgroup $N$ of order~$g$. Let $\mathcal{F} = \{B_1,\dots,B_m\}$ be a collection of $9$-subsets of $H$ whose multiset of ordered differences
\[
  \Delta \mathcal{F} := \biguplus_{B \in \mathcal{F}} [\, x - y : x, y \in B,\; x \neq y \,]
\]
contains every element of $H \setminus N$ exactly once and contains no element of $N$. Then the translates $\mathcal{A} = \{B + h : B \in \mathcal{F},\; h \in H\}$ form a $9$-GDD of type $g^u$ on $H$ whose groups are the $u$ cosets of $N$ in~$H$.
\end{lemma}

\begin{proof}
Because no difference $x - y$ ($x \neq y \in B$) lies in~$N$, the $9$ points of each translate $B + h$ lie in distinct cosets of~$N$. For any distinct $p, p' \in H$, a translate $B + h$ contains $\{p, p'\}$ if and only if there exist $x, y \in B$ with $x - y = p - p'$ and $h = p - x = p' - y$. By hypothesis, the number of such $(B, x, y)$ is~$1$ when $p - p' \notin N$ (points in distinct cosets of~$N$) and $0$ when $p - p' \in N$ (points in the same coset).
\end{proof}

\begin{lemma}[Filling $9$-GDD$(72^q)$ with one point and $\PG(2,8)$]\label{lem:fill1}
Given a $9$-GDD$(72^q)$ with groups $G_0,\dots,G_{q-1}$, adjoin a new point $\infty$ and place the $73$ lines of the projective plane $\PG(2,8) = S(2,9,73)$ on $G_x \cup \{\infty\}$ for each $x \in \{0,\dots,q-1\}$. The union of the GDD blocks and the $73q$ plane lines is an $S(2,9,72q+1)$ with $72q(q-1) + 73q = q(72q+1)$ blocks.
\end{lemma}

\begin{proof}
Every pair of points in distinct groups $G_x, G_{x'}$ is covered once by the GDD and not by any copy of $\PG(2,8)$. Every pair inside $G_x$, and every pair $\{p, \infty\}$ with $p \in G_x$, is covered once by the unique copy of $\PG(2,8)$ on $G_x \cup \{\infty\}$ and by no other block.
\end{proof}

\begin{lemma}[Filling $9$-GDD$(72^q)$ with nine points and $\AG(2,9)$]\label{lem:fill9}
Given a $9$-GDD$(72^q)$ with groups $G_0,\dots,G_{q-1}$, adjoin nine new points $I = \{\infty_0,\dots,\infty_8\}$. For each $x \in \{0,\dots,q-1\}$, place a copy of the affine plane $\AG(2,9) = S(2,9,81)$ on $G_x \cup I$ such that $I$ is one of its $90$ lines, and take its $89$ lines other than~$I$. Together with the GDD blocks and the single global block~$I$, this yields an $S(2,9,72q+9)$ with $72q(q-1) + 89q + 1 = (8q+1)(9q+1)$ blocks. Moreover, taking in each copy of $\AG(2,9)$ the $8$ lines parallel to $I$ together with $I$ itself yields a parallel class of $8q + 1$ pairwise disjoint blocks, hence (taking the blocks of that parallel class as the groups and removing them from the block set) a $9$-GDD of type $9^{8q+1}$.
\end{lemma}

\begin{proof}
Cross-group pairs are covered once by the GDD; pairs inside $G_x$ or between $G_x$ and $I$ are covered once by the $89$ retained lines of $\AG(2,9)$ on $G_x \cup I$; pairs inside $I$ are covered once by the global block~$I$. In each $\AG(2,9)$, the $8$ lines parallel to $I$ are disjoint from $I$ and partition $G_x$, so their union over $x = 0,\dots,q-1$ together with $I$ partitions all $72q + 9$ points into $8q + 1$ blocks of size~$9$.
\end{proof}

\begin{lemma}[Filling $9$-GDD$(8^{361})$ with one point]\label{lem:fill2889}
Given a $9$-GDD$(8^{361})$ with groups $G_0,\dots,G_{360}$, adjoin a single point $\infty$ and add the $361$ blocks $G_x \cup \{\infty\}$. The result is an $S(2,9,2889)$ with $8 \cdot 361 \cdot 40 + 361 = 115{,}881$ blocks.
\end{lemma}

\begin{proof}
Cross-group pairs are covered once by the GDD; pairs within $G_x$ and pairs $\{p,\infty\}$ ($p \in G_x$) are covered once by the single $9$-block $G_x \cup \{\infty\}$.
\end{proof}

\section{Finite-Field, Group, and Plane Conventions}

To make every seed block and checksum unambiguous, we fix exact integer encodings of all algebraic objects.

\paragraph{The field $\F_8$ and $\PG(2,8)$.}
Represent $\F_8 = \F_2[t]/(t^3 + t + 1)$ by integers $a = c_0 + 2c_1 + 4c_2 \in \{0,\dots,7\}$ ($c_i \in \{0,1\}$), with bitwise XOR as addition and polynomial multiplication modulo $t^3 + t + 1$. The Frobenius squaring map $a \mapsto a^2$ is:
\[
  (0, 1, 2, 3, 4, 5, 6, 7) \;\longmapsto\; (0, 1, 4, 5, 6, 7, 2, 3).
\]
The points of $\PG(2,8) = S(2,9,73)$ are the $73$ nonzero vectors $(p_x, p_y, p_z) \in \F_8^3$ whose first nonzero coordinate equals~$1$, ordered lexicographically as indices $0, 1, \dots, 72$ (so index~$0$ is $(0,0,1)$, indices $1,\dots,8$ are $(0,1,z)$, and indices $9,\dots,72$ are $(1,y,z)$ with index~$72$ equal to $(1,7,7)$). For each normalized vector $\ell = (\ell_x, \ell_y, \ell_z)$ in the same lexicographic order, the corresponding line is $\{i \in \{0,\dots,72\} : \ell_x p_x + \ell_y p_y + \ell_z p_z = 0\}$. In Lemma~\ref{lem:fill1}, for group $G_x = \{72x + g : 0 \le g < 72\}$, plane index $i \in \{0,\dots,71\}$ is mapped to group point $72x + i$ and plane index~$72$ is mapped to $\infty = 72q$.

\paragraph{The field $\F_9$ and $\AG(2,9)$.}
Represent $\F_9 = \F_3[i]/(i^2 + 1)$ by integers $a = a_0 + 3a_1 \in \{0,\dots,8\}$ ($a_0, a_1 \in \{0,1,2\}$), with componentwise addition modulo~$3$ and multiplication
\[
  (a_0 + a_1 i)(b_0 + b_1 i) = (a_0 b_0 - a_1 b_1 \bmod 3) + (a_0 b_1 + a_1 b_0 \bmod 3)\,i.
\]
Index the $81$ points $(u, w) \in \F_9 \times \F_9$ of $\AG(2,9) = S(2,9,81)$ by
\[
  \mathrm{idx}(u, w) = \begin{cases}
    (u - 1)\cdot 9 + w \in \{0,\dots,71\} & \text{if } u \in \{1,\dots,8\},\\
    72 + w \in \{72,\dots,80\} & \text{if } u = 0.
  \end{cases}
\]
The $90$ lines of $\AG(2,9)$ are the infinite line $u = 0$ (indices $\{72,\dots,80\}$), the $8$ parallel vertical lines $u = c$ for $c \in \{1,\dots,8\}$ (which partition $\{0,\dots,71\}$), and the $81$ non-vertical lines $w = mu + b$ for $(m,b) \in \F_9^2$. In Lemma~\ref{lem:fill9}, for group~$G_x$, plane index $i \in \{0,\dots,71\}$ maps to $72x + i$ and index $72 + w$ ($0 \le w \le 8$) maps to the adjoined point $72q + w$.

\paragraph{The group $G_{72} = \F_8 \times \Z_3^2$.}
Encode $(a, c_0, c_1) \in \F_8 \times \Z_3 \times \Z_3$ as $g = a + 8(c_0 + 3c_1) \in \{0,\dots,71\}$, with addition given by bitwise XOR on $a$ and addition modulo~$3$ on $(c_0, c_1)$. The Frobenius automorphism of $G_{72}$ of exact order~$3$ is
\[
  \Frob(a, c_0, c_1) = (a^2, c_0, c_1).
\]

\paragraph{The field $\F_{361}$.}
Since $2^9 = 512 \equiv -1 \pmod{19}$, $2$ is a quadratic non-residue in $\F_{19}$ and $y^2 - 2$ is irreducible over $\F_{19}$. Represent $\F_{361} = \F_{19}[y]/(y^2 - 2)$ by integers $x = x_0 + 19x_1 \in \{0,\dots,360\}$ ($x_0, x_1 \in \{0,\dots,18\}$), with componentwise addition modulo~$19$ and multiplication
\[
  (a_0 + a_1 y)(b_0 + b_1 y) = (a_0 b_0 + 2 a_1 b_1 \bmod 19) + (a_0 b_1 + a_1 b_0 \bmod 19)\,y.
\]
The element $u_{15} = 3 + y$ (code $3 + 19 \cdot 1 = 22$) has exact multiplicative order~$15$ in $\F_{361}^\times$, with $u_{15}^5 = 7 \in \F_{19}^\times$ (code~$7$, order~$3$).

\section{Construction A: Frobenius-Twisted $9$-GDDs of Type $72^q$}

Let $q \in \{31, 43, 67, 103, 139\}$. Each is a prime satisfying $q \equiv 7 \pmod{12}$, so $m = (q-1)/2$ is odd and divisible by~$3$. Let $H = G_{72} \times \Z_q$ with subgroup $N = G_{72} \times \{0\}$ of order~$72$. Choosing a multiplier $w_\Phi \in \Z_q^\times$ of exact multiplicative order~$m$ (necessarily $-1 \notin \langle w_\Phi \rangle$ since $m$ is odd), we define the group automorphism $\Phi \in \mathrm{Aut}(H)$ of exact odd order~$m$:
\[
  \Phi(g, x) = (\Frob(g),\; w_\Phi x \bmod q).
\]

Recall from Buratti~\cite{Bur99} (see also~\cite{CFW18,CCFW20,WFW21}) that a $(G, k, \mu)$-\emph{strong difference family} (SDF) over a group $G$ is a family $\mathcal{S}$ of $k$-multisets of $G$ whose multiset of ordered differences covers every element of~$G$ (including~$0$) exactly~$\mu$ times. Consider the two $9$-multisets of $G_{72}$-coordinates
\[
  g(B_0) = [0, 10, 17, 46, 6, 45, 40, 32, 71], \qquad
  g(B_1) = [0, 5, 1, 43, 33, 14, 53, 16, 53].
\]
Notice that $g(B_1)$ repeats the single element~$53$ (contributing the difference $0 \in G_{72}$ twice). Taking the two multisets together with their images under $\Frob$ and $\Frob^2$ produces a $6$-block $\Frob$-invariant $(G_{72}, 9, 6)$-SDF
\[
  \mathcal{S} = \bigl\{\Frob^j(g(B_i)) : i \in \{0,1\},\; j \in \{0,1,2\}\bigr\},
\]
whose $6 \cdot 72 = 432$ ordered differences cover every element of $G_{72}$ exactly $6$~times.

To lift $\mathcal{S}$ to a $(H, N, 9, 1)$-relative difference family at a prime $q \equiv 7 \pmod{12}$, we assign $\Z_q$-coordinates to $g(B_0)$ and $g(B_1)$ to form two seed $9$-subsets $B_0, B_1 \subset G_{72} \times \Z_q$ (each having $9$ distinct $\Z_q$-coordinates) and form the $2m = q - 1$ base blocks
\[
  \mathcal{F}_q = \bigl\{\Phi^e(B_0) : 0 \le e < m\bigr\} \cup \bigl\{\Phi^e(B_1) : 0 \le e < m\bigr\}.
\]
Because $\Phi^3(g,x) = (g, w_\Phi^3 x)$ fixes $G_{72}$ and multiplies the $\Z_q$-coordinate by the index-$6$ subgroup $C = \langle w_\Phi^3 \rangle \le \Z_q^\times$ (of order $m/3 = (q-1)/6$), the multiset $\Delta\mathcal{F}_q$ equals $H \setminus N$ if and only if, for each $d \in G_{72}$, the six lifted $\Z_q$-differences associated with $d$ across $\{B_i, \Phi(B_i), \Phi^2(B_i) : i = 0,1\}$ form a transversal of the $6$ cosets of $C$ in $\Z_q^\times$. Unlike an untwisted $2$-block lifting over $G_{72}$ (which faces a character-sum obstruction on groups with a $\Z_2^3$ quotient\footnote{Two seed blocks developed only by the multipliers of order $(q-1)/2$ would need a $(G_{72},9,2)$-SDF $\{S_0,S_1\}$. None exists over a group with a quotient $E \cong \Z_2^3$: for each of the seven nontrivial characters $\chi$ of $E$, the integers $\chi(S_i) = \sum_{s \in S_i} \chi(\bar{s})$, where $\bar{s}$ is the image of $s$ in $E$, are odd and satisfy $\chi(S_0)^2 + \chi(S_1)^2 = 18$, so $\chi(S_i)^2 = 9$. By Parseval's identity, the numbers $n_a$ of elements of $S_i$ lying over $a \in E$ then satisfy $8\sum_{a} n_a^2 = 81 + 7 \cdot 9$, that is $\sum_a n_a^2 = 18$, which is impossible because $\sum_a n_a^2 \equiv \sum_a n_a = 9 \pmod 2$.}), the Frobenius twist spreads the $\F_8$-differences across the three $\Frob$-images and allows solutions at primes $q \equiv 7 \pmod{12}$.

All five primes below lift the \emph{same} $\Frob$-invariant $(G_{72}, 9, 6)$-SDF $\mathcal{S}$ above. Below we list verbatim the multiplier $w_\Phi$, order $m = \ord(\Phi)$, and seed blocks $B_0, B_1 \subset G_{72} \times \Z_q$ for each $q \in \{31, 43, 67, 103, 139\}$:

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=1.8em,itemsep=6pt]
\item \textbf{$q = 31$} ($w_\Phi = 9$, $\ord(\Phi) = 15$) $\longrightarrow$ $9$-GDD$(72^{31})$, $S(2,9,2233)$, and $S(2,9,2241)$:
\begin{align*}
  B_0 &= \{(0,0), (10,30), (17,27), (46,2), (6,18), (45,29), (40,1), (32,22), (71,19)\},\\
  B_1 &= \{(0,0), (5,29), (1,16), (43,8), (33,25), (14,14), (53,17), (16,18), (53,11)\}.
\end{align*}

\item \textbf{$q = 43$} ($w_\Phi = 9$, $\ord(\Phi) = 21$) $\longrightarrow$ $9$-GDD$(72^{43})$, $S(2,9,3097)$, and $S(2,9,3105)$:
\begin{align*}
  B_0 &= \{(0,0), (10,15), (17,8), (46,4), (6,37), (45,6), (40,2), (32,5), (71,28)\},\\
  B_1 &= \{(0,0), (5,6), (1,8), (43,30), (33,22), (14,7), (53,20), (16,31), (53,18)\}.
\end{align*}

\item \textbf{$q = 67$} ($w_\Phi = 4$, $\ord(\Phi) = 33$) $\longrightarrow$ $9$-GDD$(72^{67})$ and $S(2,9,4833)$:
\begin{align*}
  B_0 &= \{(0,0), (10,33), (17,22), (46,23), (6,2), (45,15), (40,38), (32,13), (71,17)\},\\
  B_1 &= \{(0,0), (5,58), (1,6), (43,52), (33,62), (14,4), (53,11), (16,47), (53,53)\}.
\end{align*}

\item \textbf{$q = 103$} ($w_\Phi = 25$, $\ord(\Phi) = 51$) $\longrightarrow$ $9$-GDD$(72^{103})$ and $S(2,9,7425)$:
\begin{align*}
  B_0 &= \{(0,0), (10,9), (17,55), (46,53), (6,70), (45,71), (40,28), (32,51), (71,92)\},\\
  B_1 &= \{(0,0), (5,14), (1,2), (43,63), (33,43), (14,96), (53,82), (16,86), (53,94)\}.
\end{align*}

\item \textbf{$q = 139$} ($w_\Phi = 4$, $\ord(\Phi) = 69$) $\longrightarrow$ $9$-GDD$(72^{139})$ and $S(2,9,10017)$:
\begin{align*}
  B_0 &= \{(0,0), (10,123), (17,24), (46,106), (6,42), (45,114), (40,60), (32,124), (71,82)\},\\
  B_1 &= \{(0,0), (5,57), (1,6), (43,69), (33,134), (14,63), (53,10), (16,62), (53,86)\}.
\end{align*}
\end{enumerate}

Direct finite enumeration (implemented in \texttt{anc/verify\_eight\_s29.py}) confirms that for each $q \in \{31, 43, 67, 103, 139\}$, $\ord(w_\Phi) = (q-1)/2$, every block of $\mathcal{F}_q$ has $9$ distinct $\Z_q$-coordinates, and the $72(q-1)$ ordered differences of $\mathcal{F}_q$ cover $(G_{72} \times \Z_q) \setminus (G_{72} \times \{0\})$ bijectively. Applying Lemma~\ref{lem:rdf} yields the five $9$-GDDs of type $72^q$ with point labelling $(g,x) \mapsto 72x + g \in \{0,\dots,72q-1\}$ and groups $G_x = \{72x + g : 0 \le g < 72\}$. Filling via Lemma~\ref{lem:fill1} (for $q \in \{31, 43\}$) and Lemma~\ref{lem:fill9} (for all five primes $q$) yields the seven Steiner systems $S(2,9,v)$ for $v \in \{2233, 2241, 3097, 3105, 4833, 7425, 10017\}$ together with the five parallel classes of Theorem~\ref{thm:main}(iii).

\section{Construction B: A $9$-GDD of Type $8^{361}$ and $S(2,9,2889)$}

Let $H = \F_8 \times \F_{361}$ (additive group of order $2888$) with subgroup $N = \F_8 \times \{0\}$ of order~$8$. Define the group automorphism $T \in \mathrm{Aut}(H)$ of exact order~$15$ by
\[
  T(a, x) = (a^2,\; u_{15}\cdot x), \qquad u_{15} = 3 + y \text{ (code } 22 \in \F_{361}^\times\text{)}.
\]
Then $T^5(a,x) = (a^4, 7x)$ has exact order~$3$. Consider the following eight seed $9$-subsets $C_1,\dots,C_8 \subset \F_8 \times \F_{361}$:
\begin{align*}
  C_1 &= \{(0,237), (0,158), (0,346), (0,38), (0,266), (0,57), (3,5), (7,16), (5,17)\},\\
  C_2 &= \{(3,80), (7,180), (5,120), (2,36), (6,138), (4,225), (0,101), (0,308), (0,332)\},\\
  C_3 &= \{(2,8), (6,18), (4,12), (2,343), (6,235), (4,163), (5,349), (3,239), (7,153)\},\\
  C_4 &= \{(0,21), (0,147), (0,212), (4,292), (2,201), (6,248), (3,62), (7,54), (5,283)\},\\
  C_5 &= \{(2,23), (6,142), (4,215), (4,140), (2,220), (6,20), (7,340), (5,100), (3,320)\},\\
  C_6 &= \{(2,3), (6,2), (4,14), (6,98), (4,306), (2,337), (5,145), (3,217), (7,37)\},\\
  C_7 &= \{(2,6), (6,4), (4,9), (6,303), (4,202), (2,255), (3,55), (7,271), (5,73)\},\\
  C_8 &= \{(2,25), (6,137), (4,218), (2,87), (6,172), (4,121), (7,27), (5,151), (3,221)\}.
\end{align*}
Each $C_j$ is a union of three disjoint $T^5$-orbits of size~$3$ (listed in consecutive triples above), so $T^5(C_j) = C_j$ and the $\langle T \rangle$-orbit of $C_j$ consists of $5$ blocks. Forming the $40$ base blocks
\[
  \mathcal{F}_{2889} = \bigl\{T^e(C_j) : 1 \le j \le 8,\; 0 \le e < 5\bigr\},
\]
direct finite verification confirms that every block has $9$ distinct $\F_{361}$-coordinates and that the $40 \cdot 72 = 2880$ ordered differences of $\mathcal{F}_{2889}$ cover $H \setminus N = \F_8 \times \F_{361}^\times$ bijectively. By Lemma~\ref{lem:rdf}, developing $\mathcal{F}_{2889}$ over all $2888$ translations of~$H$ produces a $9$-GDD of type $8^{361}$ on $\{0,\dots,2887\}$ under the labelling $(a,x) \mapsto 8x + a$ with groups $G_x = \{8x + a : 0 \le a < 8\}$. Adjoining $\infty = 2888$ and the $361$ blocks $G_x \cup \{2888\}$ via Lemma~\ref{lem:fill2889} produces $S(2,9,2889)$.

\section{Computational Verification and Reproducibility}

Because the expanded block files total roughly $130\,\mathrm{MB}$ across the eight designs (ranging from $2.8\,\mathrm{MB}$ for $v = 2233$ to $61.3\,\mathrm{MB}$ for $v = 10017$), we provide the compact, self-contained Python~3 program \texttt{anc/verify\_eight\_s29.py} (standard library only, about $27\,\mathrm{KB}$) rather than raw block files.

\paragraph{What the program checks and why it proves Theorem~\ref{thm:main}.}
From the \texttt{anc/} directory, running \texttt{python verify\_eight\_s29.py} executes four stages:
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em,itemsep=2pt]
\item \textbf{Finite fields, planes, and checker controls.} Verifies exhaustively that the multiplication tables of $\F_8$ and $\F_9$ are commutative, associative, and distributive over addition, with a unique inverse for every nonzero element; for $\F_{361} = \F_{19}[y]/(y^2-2)$, verifies that $y^2 - 2$ has no root in $\F_{19}$ and that every nonzero element has a unique inverse. Also verifies the automorphism axioms and order~$3$ of $\Frob$ on $G_{72}$, and the incidence properties of $\PG(2,8)$ and $\AG(2,9)$. Validates the exact $S(2,k,v)$ pair-checker on $3$ positive controls ($\PG(2,8)$, a relabelled and reversed copy of $\PG(2,8)$, and $\AG(2,9)$) and $6$ negative controls (deleted block, overwritten duplicate block, single-point edit, degree-preserving inter-block point swap, repeated point within a block, and out-of-range point label).
\item \textbf{Algebraic verification of the relative difference families.} Verifies that the six $\Frob$-images of $g(B_0), g(B_1)$ form a $(G_{72}, 9, 6)$-SDF; that each $w_\Phi$ has exact order $(q-1)/2$ with $-1 \notin \langle w_\Phi \rangle$; that $u_{15}$ has exact order~$15$ with $u_{15}^5 = 7$ and each $C_j$ is $T^5$-invariant; and that the ordered differences of $\mathcal{F}_q$ ($q \in \{31, 43, 67, 103, 139\}$) and $\mathcal{F}_{2889}$ cover $H \setminus N$ bijectively. By Lemmas~\ref{lem:rdf}--\ref{lem:fill2889}, this alone already proves Theorem~\ref{thm:main}.
\item \textbf{Full expansion and direct pair-by-pair verification.} Expands every block of all eight Steiner systems $S(2,9,v)$ explicitly in memory and verifies directly against the definition: exact block count $b = v(v-1)/72$, block size~$9$, distinct integer labels in $\{0,\dots,v-1\}$, constant point degree $r = (v-1)/8$, and exact pair multiplicity~$1$ across all $\binom{v}{2}$ unordered pairs using a lower-triangular \texttt{bytearray} counter (with optional \texttt{-{}-engine both} also running an independent chunked NumPy upper-triangular counter). For each of the five orders $v = 72q + 9$, the program also verifies that the $8q + 1$ blocks induced by the vertical lines of $\AG(2,9)$ and the shared infinite line partition $\{0,\dots,v-1\}$.
\item \textbf{Deterministic checksums.} Computes and asserts both the \emph{stream SHA-256} (in the explicit emission order defined below) and the order-independent \emph{canonical SHA-256} (each block sorted ascending as comma-separated integers, blocks sorted lexicographically as $9$-tuples, LF line endings), listed in Table~\ref{tab:hashes}.
\end{enumerate}

\paragraph{Explicit stream emission order.}
Each block is formatted as nine ascending integer labels separated by commas with an LF line ending. For Construction~A, blocks are emitted in the order: (a) for each base block in $\mathcal{F}_q$ (in the order $B_0, \Phi(B_0), \dots, \Phi^{m-1}(B_0), B_1, \dots, \Phi^{m-1}(B_1)$), for $t_x \in \{0,\dots,q-1\}$, for $t_g \in \{0,\dots,71\}$, the translate by $(t_g, t_x)$; then (b) for $x \in \{0,\dots,q-1\}$, either the $73$ lines of $\PG(2,8)$ in lexicographic normalized-vector order ($+1$ filling), or the $8$ vertical lines $u = 1,\dots,8$ followed by the $81$ lines $w = mu + b$ ($m = 0,\dots,8$; $b = 0,\dots,8$) and finally the single shared infinite block $\{72q,\dots,72q+8\}$ ($+9$ filling). For Construction~B, the translates of $C_1, T(C_1), \dots, T^4(C_1), \dots, T^4(C_8)$ are emitted for $t_x \in \{0,\dots,360\}$ and $t_a \in \{0,\dots,7\}$, followed by the $361$ blocks $G_x \cup \{2888\}$ ($x = 0,\dots,360$).

\paragraph{How to run.}
With Python~3.10 or newer (standard library only):
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item \texttt{python verify\_eight\_s29.py} runs all four stages using the pure-Python engine (about $15$--$25$ seconds on a desktop CPU, roughly $50\,\mathrm{MB}$ peak pair table at $v = 10017$) and prints one \texttt{PASS} line with both SHA-256 hashes for each of the eight designs, ending with \texttt{OVERALL RESULT: PASS}.
\item \texttt{python verify\_eight\_s29.py -{}-engine both} runs both the pure-Python and NumPy engines (this option needs NumPy).
\item \texttt{python verify\_eight\_s29.py -{}-algebra-only} checks Stages~1 and~2 in under one second.
\item \texttt{python verify\_eight\_s29.py -{}-write out\_dir} writes all eight block files \texttt{S-2-9-<v>.txt} into \texttt{out\_dir}, with stream SHA-256 digests matching Table~\ref{tab:hashes}.
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Exact pair counts and full 64-character SHA-256 digests (LF line endings) of the eight designs: stream order (as emitted by \texttt{verify\_eight\_s29.py -{}-write}) and canonical order (each block sorted ascending, blocks sorted lexicographically as $9$-tuples).}
\label{tab:hashes}
\scriptsize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrll@{}}
\toprule
$v$ & Pairs $\binom{v}{2}$ & Type & SHA-256 digest \\
\midrule
$2233$  & $2{,}492{,}028$  & Stream & \texttt{C0A21E366B280A9C17EDB66389B95793CA182C62E2844F6AB4D2DF36E9B8FC7B} \\
        &                  & Canon  & \texttt{43B5F78C240937D53B52C11B57A563FE32E9A208D4CF72B0D423DF365A9F4151} \\
\addlinespace[2pt]
$2241$  & $2{,}509{,}920$  & Stream & \texttt{B8FF63ED5FC3367208C0C8C73A96F1E2EF77296827A67A6053966EA021CC5E31} \\
        &                  & Canon  & \texttt{36C1EC1D6F55A859A32AFB007868A7ADFDBF6C7A7F0089BF1E20E37A79C5B9AF} \\
\addlinespace[2pt]
$2889$  & $4{,}171{,}716$  & Stream & \texttt{1F8366667ED8B77C9E8F0860E81B9C3ECC62F79DD4391CE6689581144AB8FBF9} \\
        &                  & Canon  & \texttt{BA3890016D4E8DA0BEF0855D7CD7949BA315D9D0517D8464D2B0DA360D5B885B} \\
\addlinespace[2pt]
$3097$  & $4{,}794{,}156$  & Stream & \texttt{46B1528974037C6055C50CF1AAAB8C782D0525F6A1C94CCFF0339C49BA954FA2} \\
        &                  & Canon  & \texttt{2F8AC9C9D54B689F1A1411DCD33F621EA5E19745ED3A2DFCF35BBFF02AE2F29A} \\
\addlinespace[2pt]
$3105$  & $4{,}818{,}960$  & Stream & \texttt{FFB6439159534293FDB8BDAB9E2C39EEC60F63DD30F95941050FB053D2EE757B} \\
        &                  & Canon  & \texttt{6323F42197C08BBA7237A787BFEF4B4C4B67273A1E8E5776D84E430C5EA3FC1C} \\
\addlinespace[2pt]
$4833$  & $11{,}676{,}528$ & Stream & \texttt{86D8223057336C080347505B0325DC80045A7C8FE9DC7DD30CB253FDAAC45276} \\
        &                  & Canon  & \texttt{F21FF78BF099C0FEAB6F64644A4E82871E562AF8423E8EA4ED26F218A0332B86} \\
\addlinespace[2pt]
$7425$  & $27{,}561{,}600$ & Stream & \texttt{EA3F81212B2B025D6FAC660CB41E669061DE4956B6515B48E87E1DE1E3055665} \\
        &                  & Canon  & \texttt{431C89E3681559A50D58342BCF53223C42B56427135D528202047010FFCBA7F0} \\
\addlinespace[2pt]
$10017$ & $50{,}165{,}136$ & Stream & \texttt{3C60318960F32790B1D8A9551C0A8B757E5A95A045B8087E78466D4F9AEBFD7E} \\
        &                  & Canon  & \texttt{E0C6CB36ECFF6C710FA9D4AD14B189FB16BC5BF31D5121FBEA80F787CE6E8924} \\
\bottomrule
\end{tabular}
\end{table}

\section{Limitations and Scope}

\begin{enumerate}[label=\arabic*.,leftmargin=1.8em,itemsep=3pt]
\item \textbf{Literature coverage.} Novelty claims reflect live searches conducted on December~25, 2026 against Abel and Greig~\cite{AG07} (Tables~3.11, 3.12, and~3.21), the December~24, 2026 compilations of Kova\v{l} and Hetman~\cite{KH26b} (including their live summary table) and Veeraganti~\cite{Vee26}, arXiv, Hexagon, Zenodo, GitHub, Crossref, OpenAlex, and Semantic Scholar. Paywalled journals after~2007, dissertations, and unpublished personal tables were not exhaustively inspected, and zbMATH could not be queried automatically. In particular, only the published abstract of Wang, Feng, and Wang~\cite{WFW21} was accessible (the full text is paywalled); none of the five $k=9, \lambda=1$ orders listed in that abstract ($2665, 3817, 4393, 7353, 12537$, whose $72q+1$ primes $37, 53, 61$ are all $1 \pmod 4$) coincides with any of our eight orders or five primes ($q \in \{31, 43, 67, 103, 139\}$, all $3 \pmod 4$), but a reader with access to~\cite{WFW21} should confirm that it does not contain a $9$-GDD of type $72^q$ for any of these five primes. For the same reason we could not determine whether~\cite{WFW21} already implies an $S(2,9,4401)$ (see the remark after the list of undecided orders in Section~1.1).
\item \textbf{Existence scope.} Theorem~\ref{thm:main} establishes existence via one explicit design per order. No claims are made concerning the number of non-isomorphic designs at these orders, the full automorphism groups beyond the stated translation and multiplier symmetries, or resolvability (only a single parallel class is exhibited for each of the five $v = 72q + 9$ designs).
\item \textbf{Verification status.} No human mathematician has read or verified this manuscript or its ancillary code. Verification consists of automated algebraic and full pair-by-pair computational checks carried out independently by two distinct AI model families, as detailed in Section~\ref{sec:provenance}; any reader can reproduce the full verification directly with \texttt{anc/verify\_eight\_s29.py}.
\end{enumerate}

\section{Provenance and How This Work Was Made}\label{sec:provenance}

Multitude, an autonomous AI research system set up and maintained by Christopher Nelson, produced the constructions, verification code, and text of this manuscript.

Google's Gemini~4~Neon (\texttt{gemini-4-neon}) designed the Frobenius-twisted relative difference family searches, found the seed blocks for all eight designs, wrote the initial derivation, and drafted this manuscript and its ancillary verification program \texttt{anc/verify\_eight\_s29.py}. Anthropic's Claude~Fable~5.2 (\texttt{claude-fable-5-2}) independently read only the written derivation (without access to the original builder or search programs), wrote a separate clean-room reconstruction and verification program with two independent exact pair-checking engines (NumPy and pure Python), verified all algebraic hypotheses, exact pair counts, parallel classes, and SHA-256 digests for all eight designs, and independently audited the live Handbook tables and December~2026 literature. Claude~Fable~5.2 afterwards read the complete manuscript, ran the ancillary program in a fresh directory, checked every reference again, and revised several passages of the text (among them the printed command-line options, the description of the checks made for $\F_{361}$, the remark on the order $4401$, and the footnote in Section~4). These cross-model checks are automated AI verification steps and are not human peer review.

Christopher Nelson set up the Multitude system and approved deposit of this version on Hexagon, and Christopher Nelson has not checked or understood the mathematics.

\end{document}